\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Growth Rates and Critical Spectra}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Realization of Arbitrary Growth Rates and Universal Critical Spectra},
  pdfsubject={Generation length and the topology of minimal classes of fixed rate},
  pdfkeywords={Algebra length, multilinear identities, minimal subshifts, compact spaces, generation}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\Spec}{Spec}

\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\U}{\mathcal U}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\Lang}{\mathcal L}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Realization of Arbitrary Growth Rates\\ and Universal Critical Spectra}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We study the number of leaves needed in products that span an
algebra from a given generating subspace. Fix a logarithmic growth rate
\(0<\theta\le1\) in base two and a nonempty compact metrizable space
\(P\). We construct a class of finite-dimensional algebras with
finitely many bilinear products. In dimension at most \(N\), the
maximum length for a \(k\)-dimensional generating subspace is
\(2^{\lceil\theta(N-k)\rceil}\). Every subclass defined by multilinear
identities either has this entire profile or has length at most linear
in \(N-k+1\). The minimal subclasses of rate \(\theta\) form a space
homeomorphic to \(P\) when containment in a subclass defines closed
sets. No subclass of that rate can be defined on finite-dimensional
algebras by polynomial identities of bounded degree. The same integral
laws work over every field. We prove the growth dichotomy by isolating
terms of identities inside complete binary trees.
\end{abstract}


\section{How much does the entire length profile determine?}\label{sec:intro}

Take the rate \(\theta=2/3\). The sequence of maximum lengths, starting
with no dimensions beyond the generating subspace, can be
\[
  1,\quad 2,\quad 4,\quad 4,\quad 8,\quad 16,\quad 16,\quad 32,\ \ldots .
\]
Even if we insist that every subclass of the same rate have this
very sequence, the minimal such subclasses can form a singleton, a
Cantor set, an interval or the Hilbert cube. The distinction between
an interval and a Cantor set here comes from which identities can
fail together. Both spaces have the cardinality of the continuum.

\subsection{Definitions and main results}

Fix a field \(K\) and finitely many named bilinear products, with no
constant symbols. A word is a planar binary tree with a product at
each internal vertex. Its degree is its number of leaves. A multilinear
identity is \(f=0\), with \(f\) a linear combination of words in which
each of the same \(d\ge2\) variables occurs once. Inputs in an evaluation
may coincide. A \emph{class} means the finite-dimensional models of
any collection of these identities. We allow infinite collections.
A subclass will always be a class in the same signature. Thus it may
impose arbitrary additional multilinear equations. These classes are
closed under subalgebras, quotients and finite direct products.

For a nonzero algebra \(A\) generated by a subspace \(S\), let
\(L(A,S)\) be the least \(d\) such that words of at most \(d\) leaves
in \(S\) span \(A\). For integers \(1\le k\le N\), \(B\ge0\), define
\begin{align*}
 \Lambda_\V(N,k)&=\max\{L(A,S): A\in\V,\ \dim A\le N,\ \dim S=k\},\\
 M_\V(B)&=\max\{L(A,S): A\in\V,\ \dim A-\dim S\le B\}.
\end{align*}
Both maxima range over generated pairs. We do not require \(S\) to
be minimal among generating subspaces. We call \(\dim A-\dim S\)
the excess. All logarithms have base two. The rate
\[
 \sigma(\V)=\lim_{B\to\infty} B^{-1}\log M_\V(B)
\]
exists and lies in \([0,1]\), as recalled in Section~\ref{sec:space}.
For \(\sigma(\V)=\theta>0\) let \(\Spec_\theta(\V)\) be the set of
inclusion-minimal subclasses of rate \(\theta\). We call them
\emph{critical cores}. For \(\W\subseteq\V\) put
\[
 Z(\W)=\{\C\in\Spec_\theta(\V):\C\subseteq\W\}.
\]
These sets are precisely the closed sets of a compact \(T_1\) topology
(Theorem~\ref{th:space}). We call this space the \emph{critical
spectrum}. Equivalently, its open subbasis tests failure of individual
multilinear identities. We use compactness in the finite-subcover sense.

\begin{theorem}[Realization at fixed growth]\label{th:main}
Fix \(0<\theta\le1\). There is a finite signature of binary products
such that for every nonempty compact metrizable space \(P\) a list of
multilinear identities with integer coefficients defines, over every
field, a class \(\V_P\) with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The rate is \(\theta\) and \(\Spec_\theta(\V_P)\) is homeomorphic to \(P\).
\item For \(\U=\V_P\) and for every subclass \(\U\subseteq\V_P\)
of rate \(\theta\),
\begin{equation}\label{eq:exact}
 \Lambda_\U(N,k)= M_\U(N-k)=2^{\lceil\theta(N-k)\rceil}
 \qquad(1\le k\le N).
\end{equation}
One generator suffices to attain \(M_\U(B)\) at every excess budget.
\item The subclasses generated by collections of critical cores, ordered
by inclusion, form a lattice isomorphic to the closed subsets of \(P\).
\item For every subclass \(\U\subseteq\V_P\) of rate \(\theta\) and every \(d\ge2\),
some finite-dimensional algebra outside \(\V_P\) satisfies all
polynomial identities of \(\U\) of degree at most \(d\), including
those with repeated variables and mixed degrees.
\item Every subclass \(\U\) of \(\V_P\) with \(\sigma(\U)<\theta\)
satisfies \(M_\U(B)\le C_\U(B+1)\) for some constant \(C_\U\).
In particular there are no intermediate positive rates.
\end{enumerate}
\end{theorem}

The defining list for \(\V_P\) uses only monomial zeros and equalities
of monomials. The signature is fixed as \(P\) and the field vary.
Part (iv) rules out a finite polynomial basis among \emph{all}
finite-dimensional algebras of the signature, even for a one-point
space. Here a polynomial is a linear combination of nonempty words,
and its degree is their maximum leaf count. The ambient class matters.
The parent can of course be defined relative to itself by the empty list.

For a computable
\(\theta\) and an effectively closed parameter set in the Hilbert cube,
the parent can have a decidable defining list and a decidable
multilinear theory over every computable field
(Theorem~\ref{th:effective}). The multilinear theory of an individual core need not be decidable.

\subsection{Background and proof strategy}

Guterman and Kudryavtsev study length bounds and slow growth for
nonassociative algebras \cite{GK20,GK22}. The profile formulation,
rate and minimal subclasses appear in \cite{Li1,Li2}. The rate alone
can already be prescribed. In one binary product,
\cite[Theorem~1.3]{Li3} realizes each rate below one over all fields
by a common list of integral laws. Those examples can require many
generators to maximize length, and admit no finite multilinear basis.
One generator always suffices at rate one
\cite[Proposition~6.2]{Li3}. The containment topology and examples
distinguishing it from the topology of complete theories appear
in \cite[Proposition~2.5 and Example~6.4]{Li4}.

Here we prescribe the critical spectrum and every entry of the
maximum-length profile simultaneously. Even passing to an arbitrary
subclass with no linear length bound preserves every entry.
Our construction uses several products. We recall the lattice
arguments with proofs to make the paper self-contained.

Symbolic constructions in polynomial identity theory have substantial
precedents. Giambruno, Mishchenko and Zaicev \cite{GMZ} realized
arbitrary real exponential bases greater than one for codimensions
in characteristic zero. Mishchenko and Valenti \cite{MV} used word
constraints in constructing families of almost nilpotent varieties.
Codimensions count independent multilinear operations at a given
degree. In \eqref{eq:exact} the bound is on the dimension of a model,
and length is the degree needed to span it. The upper bound must hold
in every model of the common identities. A further problem is to
recognize every critical subclass, including those given by additional
linear combinations of words.

Salo \cite[Lemma~4]{Salo} realizes compact zero-dimensional parameter
spaces by minimal Toeplitz fibres. Faithful symbolic extensions
\cite{Burguet} offer a broader approach to producing minimal sets via
supports of invariant measures. Our symbolic construction gives
explicit estimates for recovering real parameters from occurring words.
Occurrence tests generate our topology. Absence need not be open.
If both presence and absence
are made open, the resulting topology is zero-dimensional and can
fail to be \(\sigma\)-compact (Corollary~\ref{cor:interval}).

The proof separates the length and topology questions.
Section~\ref{sec:space} gives the lattice facts. In
Sections~\ref{sec:table}--\ref{sec:recovery}, a letter of weight \(a\)
costs \(a\) independent directions in a product tree. At the first
budget allowing each new length maximum, a near-maximal tree
determines long multiplication tables. In the aperiodic case a
second argument works as soon as no linear bound holds.
Section~\ref{sec:digits} encodes the parameters of \(P\) using one
adding machine and four data symbols. Combining the two factors proves the
theorem in Section~\ref{sec:realize}.

\section{The topology of critical cores}\label{sec:space}

Write \(\Id(\V)\) for the multilinear identities of a class, identified
with their left sides. Intersections are meets. The join \(\bigvee_i\V_i\)
is the class defined by \(\bigcap_i\Id(\V_i)\). The empty join consists
of the zero-product algebras. Write \(\V[f]\) for the subclass satisfying
\(f=0\). These conventions refer throughout to the fixed field and
signature.

\subsection{Rate facts}

We include the binary versions of the rate and lattice arguments
of \cite{Li1,Li2}. The compact containment topology is recalled
from \cite[Proposition~2.5]{Li4}. For a generated pair let \(F_i\) be the span of
words of degree at most \(i\), \(F_0=0\). Then
\(G=\bigoplus_{i\ge1}G_i\), \(G_i=F_i/F_{i-1}\), with its induced
products, belongs to all the same defining classes as \(A\).
Indeed on homogeneous inputs evaluate on representatives and project
to the sum of the input degrees, which is the same for all terms.
Multilinearity suffices for arbitrary inputs. This grading preserves
dimension, generating dimension and length, the last being the largest
occupied degree. Each occupied degree after one is a sum of two smaller
occupied degrees. At excess at most \(B\), at most \(B\) degrees follow
one, so \(L\le 2^B\). The maxima exist, since zero-product algebras
supply admissible pairs.

\begin{lemma}\label{lem:rates}
The rate exists and equals \(\inf_{B\ge1} B^{-1}\log M_\V(B)\).
For any nonempty downward directed family,
\[
 \sigma\left(\bigcap_i\V_i\right)=\inf_i\sigma(\V_i).
\]
Every class of positive rate contains a critical core of that rate.
\end{lemma}
\begin{proof}
In a graded model of excess at most \(a+b\), retain \(G_1\) and
the first \(a\) vectors of a homogeneous basis above it in order
of increasing degree, or all of them if fewer. The span of the discarded
vectors is an ideal, since products strictly increase degree. The
quotient generated by the image of \(G_1\) has length at most
\(M_\V(a)\), so the retained space lies in \(F_{M_\V(a)}\) for the
grading generators. It generates the original algebra at excess at
most \(b\). Substitution gives \(M_\V(a+b)\le M_\V(a)M_\V(b)\).
The subadditive lemma for logarithms gives the infimum formula.

At fixed \(B\), the spaces of formal multilinear polynomials in fixed
variable names through degree \(2^B\) have finite total dimension.
Choose a basis of the span of the union of the members' identities
in these degrees from that union. Directedness provides one member
satisfying every selected identity. Each of its graded models generated
in degree one at excess at most \(B\) therefore satisfies every
member's identities: higher degrees vanish automatically. Hence the
intersection has maximum \(\min_i M_{\V_i}(B)\). Commuting the two
infima gives the rate assertion. Apply Zorn's lemma to the set of
subclasses of the same rate ordered by reverse inclusion.
\end{proof}

\begin{lemma}[Finite joins]\label{lem:join}
If \(\C\) is a critical core of positive rate and \(\C\subseteq\V_1\vee\V_2\), then
\(\C\subseteq\V_1\) or \(\C\subseteq\V_2\).
\end{lemma}
\begin{proof}
Put \(\W_i=\C\cap\V_i\) and \(m=\max_i M_{\W_i}(B)\). We show
\(M_\C(B)\le3m\). Take a maximizing graded pair \((G,G_1)\) and
write \(L\) for its length. For \(i=1,2\), let \(I_i\) span the values
in \(G\) of the identities of \(\V_i\). It is a homogeneous ideal:
multiply an identity by a fresh variable on either side, and expand
inputs into homogeneous parts. Then \(Q_i=G/I_i\) belongs to
\(\W_i\), with degree one unchanged. Every identity of one class
vanishes on a tuple with an input from the other's ideal. To see this,
substitute an identity of the other class into the selected variable,
using disjoint names. This gives a common identity, hence one of \(G\).
Likewise a product of \(I_1\) and \(I_2\) in either order vanishes.

Suppose \(L>m\). All components above \(m\) belong to
\(J=I_1\cap I_2\), since both quotients have length at most \(m\).
In a nonzero top word choose an inclusion-minimal subtree with
degree \(w>m\). Then \(w\le2m\) and its value \(x\) lies in \(J_w\).
Form the external sum
\[
 E=Q_1\oplus\bigoplus_{d\ge w} J_d .
\]
Use the quotient products on the first summand, zero on two inputs
in the second, and for mixed products lift the quotient input to \(G\)
and multiply there. This is well defined since \(I_1\) annihilates
\(J\) on both sides. An evaluation with one input in the second
summand is the evaluation in \(G\) with any lifts of the other inputs.
With two or more such inputs it vanishes where two of their branches
first meet.
Thus \(E\) satisfies \(\Id(\C)\) and also \(\Id(\V_1)\), the latter
by complementary substitution in the one-input case.

Keep the quotient grading and assign degree \(d-w+1\) to \(J_d\).
The mixed products add degrees. In the subalgebra generated by
\((Q_1)_1\oplus Kx\), the original word with the subtree replaced by
\(x\) and the other leaves projected gives a nonzero value of degree
\(L-w+1\). The dimension is at most \(\dim Q_1+\dim J\le\dim G\),
so the excess is at most \(B\). Hence \(L-w+1\le m\), proving the
bound. On passing to rates at least one \(\W_i\) has the rate of
\(\C\), so minimality gives the conclusion.
\end{proof}

\subsection{Closed sets and complete theories}

\begin{theorem}\label{th:space}
For \(\sigma(\V)=\theta>0\), the sets \(Z(\W)\) are the closed sets
of a nonempty compact \(T_1\) space. For all subclasses and all sets
\(E\) of cores,
\begin{align*}
 Z\left(\bigcap_i\W_i\right)&=\bigcap_iZ(\W_i),&
 Z(\W_1\vee\W_2)&=Z(\W_1)\cup Z(\W_2),\\
 Z(\W)=\varnothing&\iff \sigma(\W)<\theta,&
 \overline E&=Z\left(\bigvee_{\C\in E}\C\right).
\end{align*}
The classes generated by cores are order-isomorphic via \(Z\) to the
closed subsets of the spectrum.
\end{theorem}
\begin{proof}
The meet formula follows by inclusion, the join formula by
Lemma~\ref{lem:join}, and the emptiness criterion by
Lemma~\ref{lem:rates}. The whole space and the empty set are obtained
from the parent and the zero-product class. Distinct cores are
incomparable, so \(Z(\C)=\{\C\}\). For closed sets with the finite
intersection property, the finite meets of the corresponding classes
form a downward directed family of rate \(\theta\). Its intersection
has rate \(\theta\) and contains a core. This is compactness. The
smallest class containing every member of \(E\) is their join, giving
the closure formula. Thus the inverse on closed sets sends \(E\) to
this join, as asserted.
\end{proof}

In particular the meet on classes generated by cores takes an
intersection and then the join of all its cores of rate \(\theta\).
Arbitrary joins correspond to closures of unions. Since
\(Z(\W)=\bigcap_{f\in\Id(\W)} Z(\V[f])\), an open subbasis consists of
\[
 U_f=\{\C:f\notin\Id(\C)\}.
\]
Call this the intrinsic topology. The \emph{full-theory topology}
also declares every complement of \(U_f\) open. It is Hausdorff and
zero-dimensional, since the membership bits distinguish theories.

\begin{proposition}\label{prop:full}
The two topologies agree if and only if the full-theory space is
compact. Equivalently, for every \(f\) there is a finite list \(G\)
of identities common to all cores in \(U_f\) such that
\(\sigma(\V[f,G])<\theta\), where the brackets impose all listed laws.
\end{proposition}
\begin{proof}
Assume full-theory compactness. Fix \(\C\notin U_f\). For each
\(\mathcal D\in U_f\) incomparability gives an identity of
\(\mathcal D\) failing in \(\C\). Their validity sets cover the
full-theory compact set \(U_f\). Finitely many suffice. Requiring
all those identities to fail gives an intrinsic neighborhood of
\(\C\) disjoint from \(U_f\). This proves equality. The converse follows
from Theorem~\ref{th:space}.

Under equality, \(U_f=Z(\W)\) for some \(\W\), so
\(\sigma(\W\cap\V[f])<\theta\). Apply Lemma~\ref{lem:rates} to the
classes \(\V[f,G]\) for finite \(G\subseteq\Id(\W)\) to obtain the
claimed list. Conversely the finite-list condition implies
\(U_f=Z(\V[G])\), making each \(U_f\) intrinsically closed.
\end{proof}

\section{From weighted words to algebras}\label{sec:table}

\subsection{Chain tables}

Let \(Q\) be a nonempty finite alphabet with a positive integer
weight \(a_i\) for each letter \(i\). A language \(T\) of finite
nonempty words is \emph{factorial} if it contains all nonempty
contiguous factors of its words. A subshift \(X\subseteq Q^{\Z}\)
is a closed set invariant under the shift and its inverse. Its
language \(\Lang(X)\) consists of its finite factors. We use the
product topology on sequences, with \(Q\) discrete. The cylinder of a
word specifies its occurrence at a given position. A subshift is
determined by its language, since cylinders form a basis. We use
\emph{minimal} to mean minimal among nonempty subshifts. Such a set
exists in every nonempty subshift by compactness and Zorn's lemma.
See \cite{LM} for the general terminology.

Use the following binary products:
\[
  \mu_{ij;u,v,w},\qquad i,j\in Q,\quad
  1\le u\le a_j,\quad 1\le v,w\le a_i .
\]
On a word \(z=i_0\cdots i_h\), the table \(C(z)\) has levels
\(V_s=K^{a_{i_s}}\), with basis \(e_{s,b}\). Its only nonzero basis
products are
\begin{equation}\label{eq:table}
 \mu_{i_s i_{s+1};u,v,w}(e_{s,v},e_{s,w})=e_{s+1,u}
 \quad(0\le s<h).
\end{equation}
The level \(s\) has degree \(2^s\). A single basis vector of level
zero generates all higher levels. Any contiguous subchain is obtained
by taking a tail subalgebra and dividing out the levels above the
chosen interval. The cost of the two endpoints can thus differ from
that of an interior level.

Write \(\A(T)\) for the class defined by the common multilinear
identities of the tables \(C(z)\), \(z\in T\). Put
\(\C_X=\A(\Lang(X))\). Using the same language over different fields
requires control of possible cancellations in multilinear identities.
For one untyped commutative medial operation, the counts of each
variable at each depth already characterize equality of terms
\cite[Proposition~1.3, Theorem~3.1 and Lemma~3.2]{JK}. We need a
version that includes letter types, coordinate requests and forbidden
words, as well as linear independence over arbitrary fields.

\begin{lemma}[Identity test]\label{lem:identity}
For a factorial \(T\), the class \(\A(T)\) has a defining list of
monomial zeros and differences of monomials independent of the field.
If \(T\) is decidable, the list is decidable and so is the multilinear
theory over any computable field. For each word \(z\) of at least two
letters there is a multilinear monomial \(p_z\) with
\[
 p_z\notin\Id(\A(T))\quad\Longleftrightarrow\quad z\in T.
\]
In particular \(\C_X\subseteq\C_Y\) if and only if \(X\subseteq Y\).
\end{lemma}
\begin{proof}
A product \(\mu_{ij;u,v,w}\) takes type \(i\) in both slots, requesting
coordinates \(v,w\), and returns type \(j\), coordinate \(u\).
For a monomial of height \(h\ge1\), measure depth from the root in
edges. An internal vertex at depth \(d\) of type \(i\to j\) prescribes
letters \(i,j\) at positions \(h-d-1,h-d\) of a word \(z\) indexed
from zero. A deepest path specifies every letter. Put the monomial
equal to zero if any prescriptions conflict, any internal coordinate
fails to match the parent request, or \(z\notin T\). Indeed any nonzero
basis evaluation must occupy just such an interval of \(h+1\) levels.

For each remaining monomial record
\[
 \left(z,\ u_{\rm root},\ (d_x,c_x)_{x}\right),
\]
where \(d_x\) and \(c_x\) are the depth and requested coordinate of
the leaf named \(x\). Equate all monomials with the same record.
To see validity, a basis evaluation with output in level \(s\) needs
the word \(z\) ending there and the input for \(x\) equal to
\(e_{s-d_x,c_x}\). These conditions also suffice, by induction up the
tree. The output is then \(e_{s,u_{\rm root}}\). Thus the record
determines the map on each table.

To prove completeness choose a record and evaluate on \(C(z)\)
at \(x=e_{h-d_x,c_x}\). Since the tree is binary,
\(\sum_x2^{-d_x}=1\), by adding the two half-weighted sums at the
root. Hence every monomial on these named inputs has total degree
\(2^h\). Any nonzero one ends at level \(h\) and therefore has the
same leaf depths and coordinates. A deepest path fixes the same
\(z\). Different output coordinates give independent basis vectors.
In a common identity the coefficient sum in each surviving record
must therefore vanish. This is also sufficient and gives completeness
without any restriction on the characteristic. The record test
gives the decidability assertions.

Finally let \(p_z\) follow the successive pairs of \(z\) from bottom
to top, always inserting the preceding product on the left and a new
variable on the right, starting with two variables. Use coordinate
one throughout. This comb is nonzero on its own table and fails to
be an identity exactly for \(z\in T\). For a subshift, single letters
are recovered from occurring pairs. This proves the inclusion claim.
\end{proof}

Two consequences will be used repeatedly in arbitrary members of
\(\A(T)\). A product inserted into a slot of the wrong type or
coordinate gives zero. On a matching edge one may change the output
coordinate of the child and the corresponding request of the parent
together, preserving the value. For example,
\[
 \mu_{ij;u,v,w}\big(\mu_{ki;v,b,c}(x,y),t\big)
 =\mu_{ij;u,v',w}\big(\mu_{ki;v',b,c}(x,y),t\big).
\]
Both facts follow by evaluation on the tables, for either slot.
A chain of successive operations whose type word is absent from
\(T\) vanishes, with arbitrary choices of slots and indices. This
follows by putting independent variables in the off-path slots and
then substituting the actual subtrees.

\subsection{The dimension cost of a path}

For a nonempty subshift let \(c_X(n)\) be the smallest weight sum
of an occurring \(n\)-letter word, with \(c_X(0)=0\). Define
\[
 H_X(0)=0,\qquad
 H_X(B)=1+\max\{n\ge0:c_X(n)\le B-1\}\quad(B\ge1).
\]

\begin{proposition}\label{prop:budget}
For \(B=N-k\) one has
\[
 \Lambda_{\C_X}(N,k)=M_{\C_X}(B)=2^{H_X(B)} .
\]
One generator attains the excess maximum. The growth rate is
\[
 \sigma(\C_X)=1/m_X,\qquad
 m_X=\lim_{n\to\infty}\frac{c_X(n)}n
     =\sup_{n\ge1}\frac{c_X(n)}n .
\]
\end{proposition}
\begin{proof}
The upper bound is immediate for length one. Otherwise, in the
associated grading of a model of excess at most \(B\), choose a nonzero word
of top degree \(L>1\) with degree-one inputs. At every vertex descend
to the child with more leaves, breaking ties arbitrarily. Read the
path upwards, writing \(b_j\) for the successive subtree degrees.
For its type word \(i_0\cdots i_h\in\Lang(X)\) we have
\[
  1=b_0<b_1<\cdots<b_h=L,\qquad b_j\le2b_{j-1}.
\]
At position \(1\le j<h\) vary the output coordinate of the subtree
to obtain \(v_{j,u}\in G_{b_j}\) for \(1\le u\le a_{i_j}\). In the
next product keep the sibling fixed and request coordinate \(u\)
from the path slot. This linear test sends \(v_{j,u}\) to the original
nonzero next value and all other \(v_{j,u'}\) to zero by the two
edge identities. More precisely, if \(T_{j,t}\) makes request \(t\) and \(y_{j+1}\)
is the original next value, then
\begin{equation}\label{eq:separate}
 T_{j,t}(v_{j,u})=\delta_{tu}y_{j+1},\qquad y_{j+1}\ne0 .
\end{equation}
Thus \(\dim G_{b_j}\ge a_{i_j}\). At equality the vectors form a
basis and the kernels of these tests intersect trivially. One further
dimension is needed at the root. Consequently
\begin{equation}\label{eq:cost}
 L\le2^h,\qquad 1+c_X(h-1)\le
  1+\sum_{j=1}^{h-1}a_{i_j}\le B .
\end{equation}
This proves the upper bound.

For \(B\ge1\) let \(h=H_X(B)\). Extend a minimizing interior word
of length \(h-1\) by one letter on each side in a point of \(X\).
For \(h=1\) take any occurring pair. In the resulting table generate
from one initial coordinate and quotient the top level onto one
coordinate. This is allowed since every product involving the top
level is zero. The excess is \(1+c_X(h-1)\) and the degree \(2^h\)
is reached. Adjoin \(k-1\) annihilating generators by direct sum with
a zero-product algebra. At \(B=0\) take just that algebra of dimension
\(k\).

Splitting a word gives \(c_X(n+l)\ge c_X(n)+c_X(l)\). The weights
are positive and bounded, so the superadditive lemma gives the limit
and supremum above. The inequalities
\(c_X(H_X(B)-1)\le B-1<c_X(H_X(B))\) for positive \(B\)
then give \(H_X(B)/B\to1/m_X\).
\end{proof}

\section{Recovering the critical subclasses}\label{sec:recovery}

\subsection{The weight sequence}

Write \(1/\theta=a+\beta\) with \(a\ge1\) integral and
\(0\le\beta<1\). On the two letters \(0,1\) use weights \(a,a+1\).
Let \(Z_\theta\) be the orbit closure under the shift of the sequence
\[
 z_n=\lfloor(n+1)\beta\rfloor-\lfloor n\beta\rfloor,\qquad n\in\Z .
\]
This is the usual lower mechanical word \cite[Ch.~2]{Lothaire}.
For rational \(\beta\) with reduced denominator \(q\), it is periodic
with period \(q\), including \(q=1\) for \(\beta=0\). For irrational
\(\beta\), every finite block occurs when the starting circle phase
lies in a nonempty open interval. Indeed for length \(n\) the
breakpoints are \(-j\beta\bmod 1\), \(0\le j\le n\), and the value
at a breakpoint is the one on its right. Density of the irrational
rotation supplies every such block. Each point of the orbit closure
has a phase, obtained as a subsequential limit, that forces the
coding away from breakpoints. Its shifts therefore see every block.
Thus \(Z_\theta\) is minimal in both cases. Telescoping gives
\begin{equation}\label{eq:floor}
 c_{Z_\theta}(n)=an+\lfloor n\beta\rfloor=\lfloor n/\theta\rfloor ,
\end{equation}
with the minimum attained by the block starting at zero.

Let \(D\) be a finite nonempty data alphabet, and use
\(Q=\{0,1\}\times D\) with weight determined by the first coordinate.
For a factorial language \(T\) on \(Q\) let \(X_T\) be the subshift
of sequences all of whose finite factors belong to \(T\). Assume
\begin{equation}\label{eq:sandwich}
 X_T\ne\varnothing,\qquad T\subseteq\Lang(Z_\theta\times D^\Z).
\end{equation}
Some allowed words need not occur in \(X_T\). This freedom is useful
in Section~\ref{sec:effect}. Every nonempty subshift \(Y\subseteq X_T\)
projects onto \(Z_\theta\) by its minimality. Thus its minimum costs
are exactly \eqref{eq:floor}. For \(B\ge1\),
\[
 \lfloor n/\theta\rfloor\le B-1\quad\Longleftrightarrow\quad n<\theta B .
\]
The largest such nonnegative integer is \(\lceil\theta B\rceil-1\),
also when \(\theta B\) is an integer. By Proposition~\ref{prop:budget},
\(\C_Y\) and \(\C_{Z_\theta\times D^\Z}\) both have the exact law
\eqref{eq:exact}. Their intermediate class \(\A(T)\) has it as well.

\begin{example}[An integral rounding boundary]
For \(\theta=2/3\) the weights alternate between one and two.
A path of height two needs just one interior level of weight one
and a single top coordinate, so \(B=2\) suffices. Height three needs
an interior pair of total weight three and the top coordinate, hence
\(B\ge4\). This explains why the opening example has length four at
both \(B=2\) and \(B=3\). At the boundary \(B=3\), replacing
\(n<\theta B\) by a weak inequality would predict length eight.
\end{example}

\subsection{Recovery at the first budget for each height}

Chains at the binary maximum and tests along periodic words were
used in \cite[Lemma~6.1 and Example~6.3]{Li4}. Here widths vary
from one level to the next and the rate can be arbitrarily small.
The useful budgets are those at which the allowable height increases.

\begin{theorem}[Recovery]\label{th:recovery}
Assume \eqref{eq:sandwich}. Every subclass \(\U\subseteq\A(T)\)
of rate \(\theta\) contains \(\C_Y\) for some minimal nonempty
subshift \(Y\subseteq X_T\). These classes \(\C_Y\) are exactly the
distinct critical cores of rate \(\theta\). Every such \(\U\) satisfies
\eqref{eq:exact}.
\end{theorem}

The difficulty is that an extra identity of \(\U\) can be a sum of
many terms. We recover actual tables from near-optimal algebras, so
that every additional identity passes to the recovered models.

\begin{proof}
For \(n\ge1\) choose the first budget permitting height \(n+1\),
\[
 B_n=1+\lfloor n/\theta\rfloor,\qquad n<\theta B_n\le n+1.
\]
Take a pair attaining \(L=M_\U(B_n)\) and pass to its associated
grading \(G\). By the infimum formula in Lemma~\ref{lem:rates},
\(\log L\ge\theta B_n>n\). We have not yet proved the exact maximum
for \(\U\).

\smallskip\noindent\emph{Saturation of the dimension bound.}
Use the larger-child path of Proposition~\ref{prop:budget}.
Its type word \(i_0\cdots i_h\) belongs to \(T\) by the path
identities. By \eqref{eq:cost} and the weight projection,
\(n<\log L\le h\le\lceil\theta B_n\rceil=n+1\).
Thus \(h=n+1\), and
\[
 B_n\ \ge\ \dim G-\dim G_1\
 \ge\ 1+\sum_{j=1}^{n}a_{i_j}\
 \ge\ 1+\lfloor n/\theta\rfloor=B_n.
\]
Every interior component has exactly its required width. The root
has width one, and the only occupied degrees are the path degrees
\(1=b_0<b_1<\cdots<b_{n+1}=L\).

\smallskip\noindent\emph{At most two failures to double.}
Put \(r_j=b_j/2^j\). This sequence is nonincreasing, with \(r_0=1\)
and \(r_{n+1}>1/2\). The first step doubles. If a subsequent step
\(b_j\to b_{j+1}\) fails to double, its sibling has degree
strictly below \(b_j\), hence at most \(b_{j-1}\). Consequently
\[
 r_{j+1}\le \tfrac12 r_j+\tfrac14 r_{j-1}.
\]
At the first such step the new ratio is at most \(3/4\).
At the second it is at most \(3/8+1/4=5/8\).
At a third, the preceding two ratios would be at most \(5/8\)
and \(3/4\), respectively, giving \(r_{j+1}\le1/2\), a contradiction.
Cutting at these steps leaves at most three runs among the \(n\)
interior levels. One contains at least \(\lceil n/3\rceil\) levels
with every internal step doubling.

\smallskip\noindent\emph{Recovering the multiplication.}
At an exact-width interior position, the \(v_{j,u}\) are a basis
and the linear tests at the next product jointly separate the
homogeneous component by \eqref{eq:separate}. On an edge of this
run the two child degrees coincide.
A product on two basis vectors with wrong input type or requests
vanishes by the mismatch identity. An alternative output type
different from \(i_{j+1}\) is annihilated by every next test at
\(j+1\), again by mismatch. It lies in \(G_{b_{j+1}}\), so separation
at that position forces it to vanish. This is why both endpoints
are interior.

For the correct type, change both internal coordinates to obtain
\[
 \mu_{i_j i_{j+1};u,v,w}(v_{j,v},v_{j,w})
  =\mu_{i_j i_{j+1};u,1,1}(v_{j,1},v_{j,1})=:p_{j,u}.
\]
Expand the actual sibling along the basis at \(j\). Only the requested
coordinate contributes. Its coefficient \(\lambda_j\) is nonzero
because the original path value is nonzero. Varying the output
coordinate gives \(v_{j+1,u}=\lambda_j p_{j,u}\) with the same scalar
for all \(u\). Starting with \(s_j=1\) at the first position of a
run, set \(s_{j+1}=s_j^2/\lambda_j\) successively.
In the bases \(s_jv_{j,u}\) the equal-degree products now have exactly
the entries of \eqref{eq:table}.

Quotient by all degrees above the last selected degree. The direct
sum of the selected components is a subalgebra: the sum of two
distinct selected degrees lies strictly between the larger and its
double or exceeds the truncation. In the former case the gap is empty.
The last level has zero products. Thus the segment gives a table
\(C(z)\) inside a quotient of a member of \(\U\), hence in \(\U\).

\smallskip\noindent\emph{Passing to a two-sided sequence.}
Center the type words of arbitrarily long doubling runs and pass to
a diagonal subsequence agreeing eventually on each fixed window.
The resulting \(x\in Q^\Z\) lies in \(X_T\), since \(T\) is factorial.
Every finite factor of \(x\) has its table in \(\U\) by subchain
truncation. The orbit closure of \(x\) has no other factors. Choose
a minimal nonempty subshift \(Y\) in it. All its finite tables
satisfy the identities of \(\U\), so \(\C_Y\subseteq\U\).

This inclusion gives the lower bound matching the parent at every
budget. To see that each minimal \(Y\) gives a critical core, apply
the same argument to any rate-\(\theta\) subclass of \(\C_Y\), with
\(T=\Lang(Y)\). It must contain \(\C_{Y'}\) for a nonempty minimal
\(Y'\subseteq Y\), hence contains \(\C_Y\). The converse follows by
minimality of a critical core, and distinctness follows from
Lemma~\ref{lem:identity}.
\end{proof}

The proof gives more information at \(B_n\). For any pair of length
greater than \(2^n\) in \(\A(T)\) at this budget, its associated
grading has a chain of at least \(\lceil n/3\rceil\) levels in a quotient.
Now that the exact maximum is known, an extremizer in a same-rate
subclass has \(L=2^{n+1}\), so every step doubles. For such a pair,
writing \(G_{\ge t}=\bigoplus_{j\ge t}G_j\), we have
\[
 G_{\ge2}/G_{\ge 2^{n+1}}\ \cong\ C(i_1\cdots i_n),
 \qquad \sum_{j=1}^n a_{i_j}=\lfloor n/\theta\rfloor .
\]
The statement concerns the associated grading. It requires no
splitting of the original filtered algebra.

\subsection{A growth dichotomy for aperiodic languages}

For the spaces used below there is a second way to recover a
subshift. It only requires an unbounded ratio of length to budget.
A long word without short periods lets us tell when a variable in
a polynomial identity has changed depth.

\begin{theorem}[Linear bound or full profile]\label{th:gap}
Under \eqref{eq:sandwich}, suppose \(X_T\) has no periodic point.
For every subclass \(\U\subseteq\A(T)\), exactly one of the following
holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(M_\U(B)\le C(B+1)\) at all budgets for some \(C\).
\item \(\U\) contains \(\C_Y\) for a minimal nonempty \(Y\subseteq X_T\)
and satisfies \eqref{eq:exact}.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose (a) fails. First observe that, for every fixed \(d\), words
in \(T\) with a period \(p\le d\) have bounded length. Otherwise we
could fix one such \(p\) along a sequence of words of unbounded length.
A centered limit would be a \(p\)-periodic point of \(X_T\) by
factoriality. Here a finite word has period \(p\) if letters \(p\)
places apart agree wherever both are defined.

\smallskip\noindent\emph{Finding complete subtrees.}
In graded maximizing pairs take nonzero top monomials with
\(L/(B+1)\) tending to infinity. Give all leaves distinct names
before making the evaluation. Every vertex has nonzero value, so
each root-to-leaf path uses strictly decreasing occupied degrees.
The height is at most \(B\). Some depth \(J\) therefore has at
least \(L/(B+1)\) leaves.

We may rearrange this monomial to contain a complete binary subtree
of height \(m\) whenever there are at least \(2^m\) leaves at \(J\).
Here completeness means that all leaves of the subtree are at
distance \(m\) from its root. Keep the numbers of leaves and
internal vertices at every depth.
At depths less than \(J\) put the internal vertices first from the
left, and at \(J\) put the selected \(2^m\) leaves first.
There are at least \(2^{m-t}\) internal vertices at depth \(J-t\)
for \(1\le t\le m\), so the leftmost vertex at \(J-m\) has the
desired subtree. Keep each leaf's name, depth and coordinate request.
Use the original types at each depth, matching the coordinates on
each internal edge and retaining the root output coordinate.
All these operations are available in the signature. The resulting
monomial has the same record, hence the same nonzero value by
Lemma~\ref{lem:identity}.

\smallskip\noindent\emph{Isolating a record.}
Write \(y_0\cdots y_m\in T\) for the types in this subtree from
its leaves to its root. As \(m\to\infty\), pass to a centered limit
\(x\in X_T\). We show that every defining identity \(f=0\) of
\(\U\) holds on every table from \(x\). Fix one such identity of
degree \(d\) and any surviving record of its terms for the language
of \(x\). Choose a representative term \(t\) and an occurrence of
its type word in \(x\). In the long subtrees that occurrence ends
at some level \(s\), with both \(s\) and \(m-s\) tending to infinity.

Take a vertex at level \(s\) and keep its entire sibling subtree
as a reference. Read \(t\) down from the vertex. At each variable
\(v\) of depth \(a_v\) in \(t\), leave the complete subtree below it
as the input for \(v\), of height \(s-a_v\). This height is positive
for large \(s\). Match its output coordinate to the request of \(t\),
and the parent's request to the output of \(t\). This changes only
matched internal coordinates of the full monomial. Its record,
and thus its nonzero value, is unchanged.

Substitute the same inputs into \(f\) at this vertex. Consider a
term \(t'\) giving a nonzero value in the whole surrounding tree.
The expanded monomial is still multilinear in the original leaf
names. By the zero rules of Lemma~\ref{lem:identity}, it must
prescribe one type at each global depth, even if its height changed.
If \(v\) has depth \(a'_v\) in \(t'\), put \(\Delta=a'_v-a_v\).
The types on the input subtree must agree at each common depth
with those on the unchanged sibling. Thus
\[
 y_i=y_{i-\Delta}\qquad
 (0\le i\le s-a_v,\quad 0\le i-\Delta\le s).
\]
For \(\Delta>0\) this compares \(i=\Delta,\ldots,s-a_v\) to
positions starting at zero. For \(\Delta<0\) it compares
\(i=0,\ldots,s-a_v\) to positions ending at \(s-a'_v\).
Thus if \(\Delta\ne0\), the prefix ending at \(s-\min(a_v,a'_v)\)
has period \(|\Delta|\le d\). This is impossible for sufficiently
large \(s\), uniformly over the finitely many terms. Hence all
variable depths agree. The sibling fixes the type word, the input
subtrees fix the requested coordinates and the parent fixes the
output coordinate. Only the selected record can contribute.
All its terms give the same nonzero value. Since the surrounding
expression is linear in the value of \(f\), the coefficient sum for
this record is zero.

Lemma~\ref{lem:identity} now gives the assertion for all tables
from \(x\). A minimal subshift \(Y\) of its orbit closure satisfies
\(\C_Y\subseteq\U\). The minimum cost formula \eqref{eq:floor}
gives the full profile by inclusion. It grows exponentially, which
also proves exclusivity.
\end{proof}

\section{A four-letter coding of compact spaces}\label{sec:digits}

We now arrange the minimal subsystems and the topology of their
occurring words. Let \(\N=\{0,1,\ldots\}\) and take a nonempty compact
\(P\subseteq[0,1]^\N\), with points \(b=(b_e)_{e\ge0}\).
The positions of one sequence must record countably many real
coordinates. We assign each coordinate a periodic set of positions.
Within each such set, the higher digits of the same clock determine
the samples against which to compare that coordinate. This uses the
digit reversal underlying the van der Corput sequence \cite{DP}.
For other ways of coding many tracks in a subshift see \cite{Ballier}.

\subsection{The clock and the threshold rule}

If \(\beta\) is rational with reduced denominator \(q\), choose
\(\ell=q+1\). Otherwise take \(\ell=2\). We use the compact group
\(\Z_\ell=\varprojlim_s\Z/\ell^s\Z\), with addition by one. No
primality is required. Every point has a unique sequence of digits
\(u_0,u_1,\ldots\) in \(\{0,\ldots,\ell-1\}\), the lowest digit
first. Set
\[
 v(u)=\min\{j:u_j\ne0\}\quad(u\ne0),\qquad
 D_su=(u_s,u_{s+1},\ldots),\qquad
 \psi(u)=\sum_{j\ge0}u_j\ell^{-j-1}.
\]
The map \(\psi:\Z_\ell\to[0,1]\) is continuous, with at most two
preimages per value. The map \(D_s\) simply drops the first \(s\)
digits.

For phase \(\alpha\in\Z_\ell\) and \(n\in\Z\) put \(u=\alpha+n\).
When \(u\ne0\), let \(e=v(u)\). The symbol at \(n\) is a pair
\((c_n,d_n)\in D=\{0,1\}^2\) given by
\begin{equation}\label{eq:digits}
 c_n=e\bmod 2,\qquad
 d_n=\begin{cases}
   1&\psi(D_{e+1}u)<b_e,\\
   0&\psi(D_{e+1}u)>b_e.
 \end{cases}
\end{equation}
At equality allow either data bit. At \(u=0\) allow either bit in
each position of the pair. Denote the set of configurations admitted
by some phase by \(X_b\), and put \(X_P=\bigcup_{b\in P}X_b\).
A phase is regular for \(b\) if it avoids \(u=0\) and every equality
in \eqref{eq:digits} along the entire orbit. Let \(Y_b\) be the
closure of the configurations from regular phases for \(b\).

For fixed \(n,e\), equality in \eqref{eq:digits} excludes only finitely
many phases, since the low digits have finitely many choices and
\(\psi\) is at most two-to-one. The same is true of a singularity at
\(n\). Thus only countably many phases are irregular, and regular
ones are dense since every nonempty digit cylinder is uncountable.
In particular this construction also works for \(b_e=0,1\).

\begin{lemma}[Occurrence and minimality]\label{lem:min}
The sets \(X_P,X_b,Y_b\) are nonempty subshifts. For each finite
data word \(w\), the set
\(O_w=\{b\in P:w\in\Lang(Y_b)\}\) is relatively open in \(P\).
The minimal nonempty subsystems of \(Z_\theta\times X_P\) are exactly
\[
 Z_\theta\times Y_b,\qquad b\in P.
\]
\end{lemma}
\begin{proof}
The relation on parameters, phases and configurations defined by
the relaxed rule is closed. At a violating position a finite residue
fixes \(e\), and a wrong clock bit or a strict inequality witnesses
failure in an open neighborhood. Compact projection gives closedness
of \(X_P,X_b\). Shifting advances the phase by one and preserves
regularity, giving shift invariance in both directions.

A cylinder meeting \(Y_b\) meets a configuration from a regular phase.
Place \(w\) at zero. Its finite collection of valuations and strict
inequalities remains valid on a single residue class modulo \(\ell^s\)
and a neighborhood of \(b\), by continuity. For every nearby parameter
there is a regular phase in that residue class. This proves openness.
It also shows that \(w\) is forced for every phase of \(X_b\) in
that residue class, irrespective of choices at other positions.

In an arbitrary point of \(X_b\), producing the block \(w\) therefore
requires only a shift in one prescribed residue class modulo \(\ell^s\).
For any desired weight block at a periodic slope, there is also a
residue condition modulo \(q\). They can be met together by coprimality.
At an irrational slope the desired weight block is forced on an open
interval of circle phases. Along the specified progression the step
on the circle is \(\ell^s\beta\), which is irrational. Density again
gives the two blocks together.

Thus every word of \(Z_\theta\times Y_b\) occurs in every point of
\(Z_\theta\times X_b\). By matching longer and longer central windows,
the orbit closure of each such point contains \(Z_\theta\times Y_b\).
Applying this to a point of the product \(Z_\theta\times Y_b\)
itself proves minimality. A minimal subsystem of the full
product contains a point belonging to one of these relaxed fibres,
so it equals the indicated minimal product.
\end{proof}

The coprimality condition has a concrete role. If the weight word
alternates and one takes \(\ell=2\), then the relative parity of the
weight phase and the clock phase is invariant under the shift.
The clock parity is recoverable from a finite window, as shown below.
Both relative parities occur, so the product would split into two
nonempty clopen invariant sets.

\subsection{Reading a real coordinate from a finite word}

The coding must distinguish nearby real coordinates without asking
which words are absent. The clock bit is what makes it possible to
recognize the correct sampling positions in a block of unknown phase.

\begin{lemma}[Uniform decoding]\label{lem:decode}
For \(e\ge0,\ r\ge1\), every word from \(X_b\) of length
\(\ell^{e+1+r}\) identifies all its positions of valuation \(e\).
If \(p_e(w)\) is the fraction of data ones among those positions,
then
\begin{equation}\label{eq:error}
                   |p_e(w)-b_e|\le\ell^{-r}.
\end{equation}
The estimate includes all choices at the relaxed boundaries.
Every point of \(X_P\) is aperiodic.
\end{lemma}
\begin{proof}
First, \(\ell^{k+1}\) successive clock bits determine the initial
phase modulo \(\ell^k\). Suppose two possible phases differ first at
digit \(j<k\). Among the positions choose one where the first phase
plus the index is congruent to \(\ell^{j+1}\) modulo \(\ell^{j+2}\).
Such a position exists in the window. The two valuations are \(j+1\)
and \(j\), respectively. Their parities disagree, and neither position
is singular. This proves the assertion. A period would therefore
be divisible by \(\ell^k\) for every \(k\), which excludes a positive
period. Taking \(k=e+1\) identifies the required positions.

Set \(m=\ell^r\). Fix the first nonzero digit at position \(e\) to
one of \(1,\ldots,\ell-1\). In a window of length \(\ell^{e+1+r}\)
the residues of \(\alpha+n\) modulo this length occur exactly once.
Thus on this group of \(m\) positions the next \(r\) digits run
through all possibilities. Reversal gives one sample assigned to
each closed bin
\[
              [j/m,(j+1)/m],\qquad 0\le j<m .
\]
For \(mb_e\) nonintegral, the number of ones lies between
\(\lfloor mb_e\rfloor\) and \(\lceil mb_e\rceil\). If \(mb_e=j\)
is integral, both neighboring bins can meet the threshold, giving
a count in \([j-1,j+1]\cap[0,m]\). Averaging the fractions for the
\(\ell-1\) choices of the nonzero digit proves \eqref{eq:error}.
\end{proof}

\begin{example}[One coordinate at resolution \(1/4\)]
For \(\ell=2\), take the window \(n=0,\ldots,7\) at phase zero.
The positions of valuation zero are \(1,3,5,7\). After dropping the
lowest digit the samples in that order are
\(0,1/2,1/4,3/4\). At \(b_0=3/5\) they give three ones and the estimate
\(p_0=3/4\). The free symbol at the singular position \(n=0\)
does not enter this count. The general estimate applies even when
a sample coincides with the threshold.
\end{example}

\begin{corollary}\label{cor:basis}
The sets \(O_w\) form a basis for the given topology on \(P\).
The minimal subshifts \(Y_b\) are pairwise distinct.
\end{corollary}
\begin{proof}
A common block of length at least \(\ell^{e+1+r}\) forces two
parameters to differ by at most \(2\ell^{-r}\) in coordinate \(e\),
by using a prefix of that length. In a neighborhood specified by
finitely many coordinates, choose \(r\) large enough for these bounds
to fit inside all the tolerances about the given point. Any sufficiently
long word of its \(Y_b\) then gives a basic set \(O_w\) contained in
that neighborhood. Use openness from Lemma~\ref{lem:min}. This also
separates distinct parameters.
\end{proof}

\section{Realization and the two topologies}\label{sec:realize}

\begin{proof}[Proof of Theorem~\ref{th:main}, parts \textup{(i)--(iii)}]
A nonempty compact metrizable \(P\) embeds in \([0,1]^\N\) by the
distances to a countable dense set for a compatible metric bounded
by one. These functions separate points, and compactness gives a
homeomorphism onto the image. Identify \(P\) with that image.

Use the product alphabet and weights of Section~\ref{sec:recovery}
with \(D=\{0,1\}^2\), and put
\[
  \V_P=\C_{Z_\theta\times X_P},\qquad
  \C_b=\C_{Z_\theta\times Y_b}\quad (b\in P).
\]
All eight letter types may be kept even when one weight symbol is
unused. The signature and integral laws are as in
Lemma~\ref{lem:identity}. Theorem~\ref{th:recovery} and
Lemma~\ref{lem:min} prove \eqref{eq:exact} and show that
\(b\mapsto\C_b\) lists all critical cores of rate \(\theta\).
Corollary~\ref{cor:basis} and the comb tests give injectivity.

For the topology, a multilinear \(f\) fails in \(\C_b\) exactly when
it fails in an occurring table. A nonzero evaluation component of a
degree-\(d\) polynomial on a chain is witnessed on at most \(d\)
consecutive levels, by looking back at most \(d-1\) steps from that
component. Thus failure is a finite union of word-occurrence tests.
In a product subshift, a pair of equal-length words occurs exactly
when each occurs in its own factor. The first factor is fixed, so
these are open tests \(O_w\) on \(P\). Conversely each \(O_w\) for
\(|w|\ge2\) is the failure set of a comb: pair \(w\) with any weight
word of the same length. One-letter occurrences are finite unions of
two-letter occurrences. By Corollary~\ref{cor:basis} this identifies
the topology in both directions. The lattice assertion follows from
Theorem~\ref{th:space}.
\end{proof}

For example, if \(P=[0,1]\), the class generated by all cores at
rational parameters already contains every core. A finite list of
these cores generates a class containing just the listed points of
the spectrum. This follows from the closure formula and illustrates
the difference between finite and infinite joins.

\subsection{Why bounded-degree laws cannot define the class}

\begin{lemma}\label{lem:finite}
Let \(T\) be factorial and \(X_T\) have no periodic point. If \(Y\)
is a nonempty subshift of \(X_T\), no class \(\U\) with
\[
                  \C_Y\subseteq\U\subseteq\A(T)
\]
can be defined among finite-dimensional algebras by polynomial
identities of bounded degree. More precisely, for each \(d\ge2\)
a finite table outside \(\A(T)\) satisfies every polynomial identity
of \(\U\) of degree at most \(d\).
\end{lemma}
\begin{proof}
Fix \(d\ge2\). Consider any polynomial of degree at most \(d\).
A failure on a table \(C(z)\) gives an assignment
and a nonzero output component on some level \(j\). Expand into
homogeneous input components by bilinearity. Every summand contributing
there uses only levels
\[
                  \max\{0,j-d+1\},\ldots,j.
\]
Project each assigned vector to that interval, using the same
projection at every occurrence of a repeated variable. Restricting
to the corresponding subchain leaves the component at \(j\) unchanged.
Terms discarded above \(j\) cannot return to it. This proves the
locality assertion for arbitrary polynomials by direct evaluation,
also over finite fields.

Let \(Y^{[d]}\) be the subshift in which each length-\(d\) word must
belong to \(\Lang(Y)\). Every shorter factor belongs as well.
Every finite table from \(Y\) belongs to \(\U\). By locality
each finite table from \(Y^{[d]}\) satisfies every identity of
\(\U\) of degree at most \(d\).

The finite directed graph with vertices the occurring
\((d-1)\)-words and edges the occurring \(d\)-words from prefix
to suffix contains a simple directed cycle, by following a point
of \(Y\). Repeating this cycle gives a periodic point of
\(Y^{[d]}\). It lies outside \(X_T\), so some finite block \(z\)
of it is absent from \(T\). We may take \(|z|\ge2\) by extending
the block if necessary. Its comb vanishes on \(\A(T)\) but is
nonzero on \(C(z)\). This is the required table.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
Take \(T=\Lang(Z_\theta\times X_P)\). The whole space
\(X_T=Z_\theta\times X_P\) has no periodic point by the clock
coordinate and Lemma~\ref{lem:decode}. Every same-rate subclass
contains a core \(\C_b\) by Theorem~\ref{th:recovery}.
Lemma~\ref{lem:finite} applies with \(Y=Z_\theta\times Y_b\),
proving (iv). Theorem~\ref{th:gap} gives (v).

For this choice of \(T\) there is also an explicit dimension bound for
the witness in (iv). The cycle length \(p\) is at most \(8^{d-1}\).
Choose \(k\) with \(\ell^{k-1}\le p<\ell^k\). Any block of length
\(p+\ell^{k+1}\) on the cycle contains two identical clock windows
of length \(\ell^{k+1}\) starting \(p\) places apart. If the block
were in \(T\), Lemma~\ref{lem:decode} would imply \(\ell^k\mid p\).
Hence we can take such a block for \(z\) and obtain
\[
 \dim C(z)\le(a+1)(p+\ell^{k+1})
            \le(a+1)(1+\ell^2)8^{d-1}.
\]
\end{proof}

\begin{corollary}\label{cor:interval}
For every \(0<\theta\le1\) there is a class with
\eqref{eq:exact} whose intrinsic critical spectrum is an interval
and whose full-theory space is not \(\sigma\)-compact.
\end{corollary}
\begin{proof}
Take \(P=[0,1]\). Each compact subset of the full-theory space maps
homeomorphically onto its image in the interval, by continuity and
the Hausdorff property of the interval. This image is closed and
zero-dimensional. It contains no nondegenerate interval, so it is
nowhere dense. The Baire category theorem rules out a countable cover
of \([0,1]\) by such images.
\end{proof}

\subsection{Comparison with symbolic extensions}

There is an independent way to obtain the purely topological parameter
space if one drops the explicit estimates. We give the deduction to
clarify the role of the coding above. By Burguet's embedding theorem
\cite[Main Theorem, \S3]{Burguet}, the product of the identity on \(P\)
with an irrational circle rotation has a faithful symbolic extension
on two symbols. Indeed the system is an aperiodic isometry for a sum
metric, of zero entropy. The entropy and periodic-point conditions,
including the asymptotic ones, follow immediately. For the small
boundary property, boundaries of metric balls meet each circle fibre
in finitely many points. Invariant measures are products of a measure
on \(P\) with Haar probability: averaging a continuous function along
the rotation gives its circle average uniformly, first for products
of continuous functions and then by approximation. Thus the boundaries
are null for every invariant probability.

Faithfulness gives a unique invariant probability over each parameter
\(b\), lifting the product of the point mass at \(b\) and Haar
probability. These lifts depend continuously on \(b\) in the weak
topology since pushforward is a continuous bijection between compact
Hausdorff spaces of invariant probabilities. Within each parameter
fibre the support of this lift is the unique minimal set: every
nonempty compact invariant subset carries an invariant probability
by orbit averaging. Each minimal set projects to a single parameter.
A cylinder meets the support precisely when its measure is positive,
an open condition. Conversely the continuous parameter map allows a
cylinder about a support point to be chosen inside the inverse image
of any prescribed neighborhood of its parameter. Thus occurrence
tests already recover the compact topology by this route.

The digit construction supplies the quantitative estimate
\eqref{eq:error} and an effective description of the parent.
Compatibility with the mechanical weight sequence follows directly
from the two residue arguments in Lemma~\ref{lem:min}. The algebraic
content of the realization depends on the recovery argument of
Theorem~\ref{th:recovery}.

\section{Effective parents and positive information}\label{sec:effect}

A computable field here has an effective enumeration of names covering
all its elements and algorithms for field operations and equality on
these names. A name of a parameter
\(b\) supplies rational approximations to \(b_e\) within \(2^{-s}\)
on input \(e,s\). A closed set in the Hilbert cube is effectively
closed when its complement is enumerated as a union of basic rational
open cylinders, relative to the cube. An enumeration of a set gives
positive information only, with repetitions and pauses allowed.
The connection between enumeration and the languages of minimal
subshifts has been studied in computability theory, in particular
in \cite{McCarthy}.

\begin{theorem}\label{th:effective}
Fix a computable \(0<\theta\le1\). Given a nonempty effectively closed
\(P\subseteq[0,1]^\N\), the parent in Theorem~\ref{th:main} can be
chosen with a decidable list of integral multilinear laws and decidable
multilinear theory over each computable field. Fix any such field and its effective presentation. For the same cores
\(\C_b\), a name of \(b\) computes an enumeration of the multilinear
nonidentities of \(\C_b\), and any such enumeration computes a name
of \(b\). The constructions are uniform in the description of \(P\)
and the parameter information for the fixed rate.
\end{theorem}
\begin{proof}
\emph{Weight words.}
For rational \(\beta\) use one period. For a fixed computable irrational
\(\beta\), the finitely many breakpoints for a given word length
are distinct computable circle points. Sort them, keeping zero as
the known endpoint, and test one rational interior point from each
interval. Strict comparisons with all other breakpoints eventually
resolve, and the endpoints give no further words. This is a decision
procedure for \(\Lang(Z_\theta)\). The choice of procedure and of
\(\ell\) is for the specified rate. We do not decide rationality from
an arbitrary real name.

\smallskip\noindent\emph{Enumerating exclusions.}
For a given data word, enumerate open violations of the relaxed rule
in the product of the Hilbert cube and \(\Z_\ell\). At a nonsingular
position a finite residue fixes \(e\) and the parity. Further digits
locate the sample \(\psi(D_{e+1}u)\) in a closed rational bin of
arbitrarily small length. A wrong bit separated by a strict inequality
is therefore effectively witnessed. At equality both bits are allowed.
A compatible finite block extends to a whole configuration by making
allowed choices independently elsewhere. Thus the word is absent
from \(X_P\) exactly when the violations together with the open
complement of \(P\) cover the whole ambient product.

A finite cover can be recognized by refining all specified clock
residues to a common modulus and subdividing the finitely many real
coordinates along the rational endpoints, testing the endpoints
as well as the open cells. By compactness a cover has a finite
subcover. Searching these finite tests in parallel for all words
enumerates the forbidden data words.

\smallskip\noindent\emph{Delaying exclusions.}
Fix a staged enumeration with a finite output at each stage. Put a
data word of length \(n\) in \(T_0\) just when none of its factors
has been excluded by stage \(n\). This test is decidable and
factorial. A word excluded at any stage cannot occur in a two-sided
point all of whose factors pass, since arbitrarily long factors
containing it would fail. Therefore \(X_{T_0}=X_P\). Take \(T\) to
consist of the pairs of words of equal length with first projection in
\(\Lang(Z_\theta)\) and second in \(T_0\). Now \(T\) is decidable,
\(X_T=Z_\theta\times X_P\), and \eqref{eq:sandwich} holds.
Lemma~\ref{lem:identity} and Theorem~\ref{th:recovery} give the
decision procedures and the same recovery and length conclusions.
Lemma~\ref{lem:finite} and Theorem~\ref{th:gap} still apply
because \(X_T\) has no periodic point. The explicit witness bound
in Section~\ref{sec:realize} is only asserted for the original parent.
A short forbidden block may survive the delayed test. We use \(\A(T)\) as the new parent. Only the parent may have been
enlarged. The topology on its cores is still generated by the same
nonidentity tests.

\smallskip\noindent\emph{From a name to nonidentities.}
Enumerate finite clock residues on which each of the positions of a
proposed data word has determined valuation and correct parity.
Require the closed sample bins to lie strictly on the required sides
of the named thresholds. These strict conditions are semidecidable
from the name. A successful test has a regular witness by density,
and every occurring word of \(Y_b\) has a regular witness which passes
at some finite precision. Thus we enumerate \(\Lang(Y_b)\).
Pair with the weight language, and enumerate failures of multilinear
polynomials by basis evaluation on the resulting finite tables.
This gives all nonidentities by definition of \(\C_b\).

\smallskip\noindent\emph{From nonidentities to a name.}
Read comb failures to enumerate the product words of length at least
two, then project to the data alphabet. To approximate \(b_e\), choose
\(r\ge1\) with \(\ell^{-r}\le2^{-s}\) and wait for any word of length
\(\ell^{e+1+r}\). It exists since the subshift is nonempty. Try all initial residues modulo \(\ell^{e+2}\) on the first
\(\ell^{e+2}\) positions. For each candidate check every clock bit
except where the shifted residue is zero. Any two candidates differing modulo
\(\ell^{e+1}\) disagree at a position that is nonsingular for both,
by Lemma~\ref{lem:decode}. Thus all passing residues agree modulo
\(\ell^{e+1}\).
Return the rational fraction of data ones at valuation \(e\) in
the whole word. Equation~\eqref{eq:error} proves the error bound.
\end{proof}

\begin{example}[A computable parameter with undecidable complete theory]
Let \(\theta=1\) and take a standard enumeration of machines on blank
input. Define \(b_e=2^{-t}\) if machine \(e\) first halts at step
\(t\ge1\), and \(b_e=0\) if it never halts. Simulating \(s\) steps
gives an approximation with error at most \(2^{-s}\), so \(b\) has
a computable name. The singleton \(P=\{b\}\) is effectively closed:
enumerate cylinders separating a coordinate from its computable value.

The distinction between \(X_b\) and \(Y_b\) matters here.
At the zero parameter the relaxed rule permits a data one at a
threshold tie, whereas all data bits in \(Y_b\) are zero.
A multilinear theory oracle for the unique critical core of the
chosen parent decides whether
\(b_e>0\). Test all data words of length \(\ell^{e+2}\), using combs
with the constant weight word, and check for a data one at a position
of valuation \(e\). When \(b_e=0\), regular configurations have no
such one, and a finite word in their closure has a regular witness.
When \(b_e>0\), choose the low digits to give valuation \(e\) at
position zero, then enough zero digits in the tail to put the entire
sample bin below \(b_e\). A regular phase in that cylinder gives the
required occurrence. The test would thus decide blank-input halting.
In particular even a decidable parent with just one critical core can
have a core with undecidable multilinear theory. The common length
profile here is simply \(2^{N-k}\).
\end{example}

\clearpage
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.
\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\small\raggedright}


\begin{thebibliography}{99}

\bibitem{Ballier}
A. Ballier, \emph{Universality in symbolic dynamics constrained by
Medvedev degrees}, preprint, 2013.
\href{https://arxiv.org/abs/1304.5418}{arXiv:1304.5418}.

\bibitem{Burguet}
D. Burguet, \emph{Embedding asymptotically expansive systems},
Monatsh. Math. \textbf{184} (2017), 21--49.
\doi{10.1007/s00605-017-1079-1}.

\bibitem{DP}
J. Dick and F. Pillichshammer, \emph{Digital Nets and Sequences:
Discrepancy Theory and Quasi-Monte Carlo Integration},
Cambridge University Press, 2010. \doi{10.1017/CBO9780511761188}.

\bibitem{GMZ}
A. Giambruno, S. Mishchenko and M. Zaicev,
\emph{Codimensions of algebras and growth functions},
Adv. Math. \textbf{217} (2008), 1027--1052.
\doi{10.1016/j.aim.2007.07.008}.

\bibitem{GK20}
A. E. Guterman and D. K. Kudryavtsev,
\emph{Upper bounds for the length of non-associative algebras},
J. Algebra \textbf{544} (2020), 483--497.
\doi{10.1016/j.jalgebra.2019.10.030}.

\bibitem{GK22}
A. Guterman and D. Kudryavtsev,
\emph{Algebras of slowly growing length},
Internat. J. Algebra Comput. \textbf{32} (2022), 1307--1325.
\doi{10.1142/S0218196722500564}.

\bibitem{JK}
J. Je\v zek and T. Kepka, \emph{Free entropic groupoids},
Comment. Math. Univ. Carolin. \textbf{22} (1981), 223--233.
\href{https://dml.cz/handle/10338.dmlcz/106070}{DML-CZ 106070}.

\bibitem{Li1}
Y. Li, \emph{Foundations of Structural Generation: Length Profiles,
Quotient Bounds and Exponential Growth Rates}, preprint, 2026.
\href{https://hexagonmath.org/2612.09237v1}{Hexagon 2612.09237v1}.

\bibitem{Li2}
Y. Li, \emph{Growth Laws and the Existence of Critical Cores in
Algebraic Generation}, preprint, 2026.
\href{https://hexagonmath.org/2612.09241v1}{Hexagon 2612.09241v1}.

\bibitem{Li3}
Y. Li, \emph{Optimal Generator Bounds for Algebraic Generation},
preprint, 2026.
\href{https://hexagonmath.org/2612.09245v1}{Hexagon 2612.09245v1}.

\bibitem{Li4}
Y. Li, \emph{Rigidity and Representations of Critical Cores in
Algebraic Generation}, preprint, 2026.
\href{https://hexagonmath.org/2612.09253v1}{Hexagon 2612.09253v1}.

\bibitem{LM}
D. Lind and B. Marcus, \emph{An Introduction to Symbolic Dynamics
and Coding}, 2nd ed., Cambridge University Press, 2021.
\doi{10.1017/9781108899727}.

\bibitem{Lothaire}
M. Lothaire, \emph{Algebraic Combinatorics on Words},
Cambridge University Press, 2002. \doi{10.1017/CBO9781107326019}.

\bibitem{McCarthy}
E. McCarthy, \emph{Cototal enumeration degrees and their applications
to effective mathematics}, Proc. Amer. Math. Soc. \textbf{146}
(2018), 3541--3552. \doi{10.1090/proc/13783}.

\bibitem{MV}
S. Mishchenko and A. Valenti, \emph{An uncountable family of almost
nilpotent varieties of polynomial growth}, J. Pure Appl. Algebra
\textbf{222} (2018), 1758--1764. \doi{10.1016/j.jpaa.2017.08.004}.

\bibitem{Salo}
V. Salo, \emph{Entropy pair realization},
Ergodic Theory Dynam. Systems \textbf{43} (2023), 2471--2488.
\doi{10.1017/etds.2021.175}.

\end{thebibliography}
\end{document}